\documentclass[11pt,a4paper]{amsart}
\usepackage{etoolbox}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,amssymb,mathtools,xcolor}
\usepackage[margin=30mm,top=29mm,bottom=27mm,headheight=15pt]{geometry}
\definecolor{ink}{RGB}{22,66,94}
\usepackage[pdfcreator={},colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}

\title[Twist gaps and Monster symmetry]{Twist Gaps and Monster Symmetry\\ in Extremal Conformal Field Theories}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{}
\AtBeginEnvironment{tabular}{\small\setlength{\tabcolsep}{4pt}}
\ifdefined{/Producer()}\fi
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\begin{abstract}
Under cyclic orbifold hypotheses we exclude Monster symmetry at $c=48,72,96,120,144,168,192,216,240$. The first case is due to Gaiotto. For non-anomalous involutions, crossing and positivity of Virasoro vacuum coefficients give a linear twist gap at every $c=24k$, $k\ge2$. A lower bound for a weighted sum of Virasoro modes gives the crossing bound $3k/4$ for every even $k$. For odd $k$ a singular-vector obstruction proves the truncated crossing bound $3(k-1)/4$ through $k=10001$ without elliptic recursion. For larger odd indices the analytic loss from $3k/4$ is $O(\sqrt k)$. The normalized trace at weight $k+1$ decays exponentially in $\sqrt k$. A shorter finite certificate for the first seven exclusions avoids both the pillow construction and the elliptic recursion.
\end{abstract}
\maketitle

\section{Results}

Let $V$ be an extremal holomorphic vertex operator algebra with $c=24k$: below weight $k+1$ it contains only Virasoro descendants of the vacuum. Its partition function is fixed \cite{r1,r2}. Let $D_k$ be the coefficient of $q^1$, the dimension of the space of weight $k+1$.

\begin{theorem}[Twist gap]
Let $m=\lfloor k/2\rfloor$, $k\ge2$. For a non-anomalous involution, every twisted primary of weight $h$ satisfies
\[
 h\ge3m/2\quad(k\text{ even or }k\le10001).
\]
For larger odd $k$, if $h<3m/2$ then $U=6k+1-8h$ satisfies
\[
 U+U^{1/3}<2\pi\sqrt k .
\]
In particular $h>3k/4-(\pi/4)\sqrt k+1/8$. The odd finite proof uses the vacuum determinant and the minimal-model classification. The analytic gap bounds use Proposition~\ref{pillow}.
\end{theorem}

\begin{theorem}[Trace bound]
For $2\le k\le17$ every involution is non-anomalous. For $2\le k\le30$ every non-anomalous involution satisfies $|a_g|<0.0015D_k$ at weight $k+1$. Under the bosonic analytic assumptions of \cite[Section~2]{r15}, $|a_g|/D_k$ is $O(\exp(-\delta\sqrt k))$ for such involutions with $\delta=4\pi/\sqrt6$.
\end{theorem}

\begin{theorem}[Monster]
For $2\le k\le10$ the Monster acts trivially on $V$.
\end{theorem}

The case $c=48$ of Theorem 1.3 is due to Gaiotto \cite{r3}, and Höhn \cite{r4} gave a conditional proof. Gaiotto noted that his argument did not settle $c=72$. The results are conditional on existence. Gaiotto also observed at the end of Section 2 of \cite{r3} that twist fields through weight $k/2$ could be excluded by the algebras they would generate. Section 4 strengthens this by crossing. Of these nine charges, $144,216,240$ pass the conjecture-based divisibility test of Lin and Pei \cite{r8}.

\section{Hypotheses}

$V$ is simple, strongly rational and holomorphic, and its twisted modules have positive conformal weight, as for a unitary theory. For $g$ of prime order $p$ the following are standard \cite{r5,r6,r7}. There is a unique $g$-twisted module $V_g$. The fixed algebra $V^g$ is strongly rational with $p^2$ simple modules, all invertible. If $F_g=\mathrm{Tr}_V\,g\,q^{L_0-k}$, then $F_g(-1/\tau)$ is the character of $V_g$, with nonnegative integer coefficients. For $p=2$ the weights of $V_g$ lie in $\tfrac12\mathbb Z$, the non-anomalous case, or in $\tfrac14+\tfrac12\mathbb Z$, the anomalous case.

We also use the cyclic orbifold type law and the order-two simple-current extension correspondence in the non-anomalous case. In particular each twisted constituent gives a local extension, with the super sign in half-integral weight. See \cite{r7,r10}.
The gap uses the Virasoro identity of Proposition~\ref{pillow}, proved inside the vacuum module. The elliptic recursion \cite{r13,r14} is used only for auxiliary checks. The exponential trace estimate also uses the bosonic analytic hypotheses of \cite{r15}.

\section{Finite sets of twined characters}

Let $v_j$ be the coefficients of $\prod_{m\ge2}(1-q^m)^{-1}$. Since $g$ fixes all Virasoro descendants of the vacuum,

\[
F_g=q^{-k}\sum_{j=0}^{k}v_jq^j+a_gq+\cdots .
\]

Let $g$ be a non-anomalous involution. Then $F_g$ is a function on $X_0(2)$. Put $D=4096\,\Delta(2\tau)/\Delta(\tau)$, so that

\[
D=4096q+\cdots,\qquad D(-1/\tau)=x^{-1}\prod_{m\ge1}(1+x^m)^{-24},\qquad x=q^{1/2}.
\]

The polar parts at the two cusps and the constant $v_k$ determine $F_g$. A twisted state of weight $h<k$ contributes $x^{-n}$ with $n=2(k-h)$ at the second cusp. Let

\[
\rho_n=24\sum_{d\mid n,\ d\ \mathrm{odd}}d .
\]

Comparing constants, the number of twisted states of weight exactly $k$ is

\[
B_k-\sum_n c_n\rho_n\ \ge\ 0,\qquad B_k=v_k+\sum_{j<k}v_j\,\rho_{k-j}. \qquad(1)
\]

Here $c_n$ is the number of twisted states at $x^{-n}$. So each twisted state has a positive cost, and the budget $B_k$ is fixed by the vacuum module alone. Only finitely many vectors $(c_n)$ are possible, and each determines $F_g$ completely.

For $c>1$ and $h>0$ the twisted Virasoro modules are Verma modules. We therefore count primaries, each with the cost of its descendants.

\emph{Anomalous involutions.} Here $F_g=\sqrt{D+64}\,L(D)$ with $L$ a Laurent polynomial. The number of states at $x^{-1/2}$ is a fixed rational number $B'_k$ minus nonnegative integers. For $k\le17$, $B'_k$ is negative or is not an integer, so there are no anomalous involutions. Gaiotto \cite{r3} found this for $k<10$. At $k=18$, $B'_{18}=140$ and the argument stops.

\emph{Odd primes.} For the Monster application we need only order three. The Laurent expansion and the exclusion of the two nontrivial phases are given in Section 7.

\section{The twist gap}

\emph{Proof of Theorem 1.1.} Suppose the lowest twisted weight is $h<k$. Choose a constituent attaining it. In the non-anomalous case $V_g$ is a sum of two invertible $V^g$-modules $X$ with $X^2=1$. So $V^g\oplus X$ is a local algebra or superalgebra, and its lowest space has a nondegenerate symmetric vacuum pairing. Indeed the scalar self-braiding is $\theta_X$ by the ribbon trace and dimension one. The leading exchange contributes $\theta_X^{-1}$, giving symmetry since $\theta_X^2=1$. Choose a vector of nonzero norm and normalize it by $\langle\varphi,\varphi\rangle=1$. Consider

\[
f(z)=\langle\varphi|\,\varphi(1)\varphi(z)\,|\varphi\rangle=\frac{P(z)}{z^{2h}(1-z)^{2h}} .
\]

The sign from exchanging two odd fields cancels the sign from the corresponding denominator. Locality makes $P$ a polynomial of degree at most $4h$ with the following symmetries. In particular inversion gives the same polynomial identity for half-integral weight, as the sign $(-1)^{2h}$ from $(1-1/z)^{2h}$ cancels the exchange sign.

\[
P(1-z)=P(z),\qquad z^{4h}P(1/z)=P(z).
\]

Indeed the substitutions permute $z,1-z,-1$ up to an overall sign in homogeneous coordinates. Their sum vanishes. A symmetric polynomial on this plane is generated by the elementary symmetric functions of degrees two and three, and in even degree the cubic occurs to even powers. Hence $P$ is a combination of $(1-z+z^2)^{2h-3b}\,(z(1-z))^{2b}$ with $0\le b\le 2h/3$. It has $\lfloor2h/3\rfloor+1$ free coefficients.

The product $\varphi\times\varphi$ lies in $V^g$. Up to weight $k$, $V^g$ contains only the Virasoro vacuum module. So $z^{2h}f(z)$ agrees with the Virasoro vacuum block at $c=24k$ through order $z^k$. This is an overdetermined linear system once $\lfloor 2h/3\rfloor<\lfloor k/2\rfloor$. For each $k\le18$ and each such $h$ we verify that it has no solution. The augmented matrix has full column rank modulo the prime $2^{61}-1$, which proves inconsistency over $\mathbb Q$.  We now give the extended argument.

\subsection{The vacuum block on the pillow}
Write $P_*(Q)=\prod_{n\ge1}(1-Q^n)^{-1}$, $Q=e^{2\pi i\tau}$, with theta constants in the nome $e^{\pi i\tau}$. Let $M$ be the irreducible Virasoro vacuum module with $c>1$ and its contravariant form, $\langle0|0\rangle=1$. Let $B(z)=\sum_lz^lR_l^tG_l^{-1}R_l$ be the reduced vacuum block of four fields of weight $h$, where $G_l$ is the Gram matrix of $M$ at level $l$ and $R_l$ the vector of Ward functionals, as in Section 8. The next statement is the vacuum case of the elliptic representation of Virasoro blocks \cite{r13}, in the geometric form of \cite[Section 7 and Appendix D]{r12}. We include a proof, because the passage from a full correlator to its projection on the vacuum module is the point that matters here.

\begin{proposition}\label{pillow}
Put $z=\theta_2^4/\theta_3^4$ and $s=(32h-c)/4$. There is a unique $\psi=\sum_{l\ge0}\psi_l$ with $\psi_l\in M_l$, $\psi_0=|0\rangle$ and, for $n>0$,
\begin{equation}\label{corner}
 (L_n-L_{-n})\psi=sn\psi\quad(n\text{ even}),\qquad (L_n-L_{-n})\psi=0\quad(n\text{ odd}).
\end{equation}
Its components of odd level vanish, and
\begin{equation}\label{pillowid}
 P_*(Q)^{c/2}(\theta_3\theta_4)^{8h}B(z)=\sum_{j\ge0}a_jQ^j,\qquad a_j=\langle\psi_{2j},\psi_{2j}\rangle .
\end{equation}
For real $h$ all $a_j$ are nonnegative.
\end{proposition}
\begin{proof}
\emph{The state.} Let $v=\sum v_l$, $v_l\in M_l$, $v_0=|0\rangle$, represent the Ward functionals of the product $\phi(2)\phi(-2)|0\rangle$ of two fields of weight $h$, normalized at level zero. If $\phi$ is a field of a larger theory, $v$ is a multiple of the projection of $\phi(2)\phi(-2)|0\rangle$ to $M$. The contravariant form on the vacuum module is nondegenerate. Its orthogonal complement in each finite grade is carried into the complement by every mode, since $L_n$ has transpose $L_{-n}$. Thus projection commutes with the modes. Equivalently one defines $v$ without an ambient theory by applying the inverse vacuum Gram matrices to the two-point Ward functionals. In either construction the Ward identities hold by pairing with every vacuum descendant. In particular, for a polynomial $f$ with $f(\pm2)=0$,
\[
 L(f)v=h\bigl(f'(2)+f'(-2)\bigr)v,\qquad L(f)=\operatorname{Res}_X f(X)T(X).
\]
\emph{Change of coordinate.} There are unique numbers $\alpha_n$ with $t+t^{-1}=\exp\bigl(\sum_{n\ge1}\alpha_nt^{1-2n}\partial_t\bigr)t$. The operator $\mathcal U=\exp\bigl(-\sum_n\alpha_nL_{-2n}\bigr)$ acts on $\prod_lM_l$, since it raises the level and each component of the result is a finite sum. By the transformation law of the stress tensor \cite{r19}, \cite[Section 5.4]{r20}, with $X=t+t^{-1}$ and $f(X)=w(t)X'(t)$,
\[
 \mathcal U\,L(f)\,\mathcal U^{-1}=\operatorname{Res}_t w(t)\Bigl(T(t)-\frac c{12}\{X,t\}\Bigr),\qquad \{X,t\}=-\frac6{(t^2-1)^2},
\]
expanded at $t=\infty$. Take $w=t^{n+1}-t^{1-n}$. Then
\[
 f=(t^n-t^{-n})(t-t^{-1})=(X^2-4)\,u_{n-1}(X/2)
\]
with the Chebyshev polynomial $u_{n-1}$ of the second kind. So $f$ is a polynomial, $f(\pm2)=0$ and $f'(2)+f'(-2)=4n(1+(-1)^n)$. The residue of $w\{X,t\}$ is $-3n$ for even $n$ and $0$ for odd $n$. Hence $\psi=\mathcal Uv$ satisfies \eqref{corner} with $s=8h-c/4$. For uniqueness, the lowest component of a difference of two solutions is killed by all $L_n$, $n\ge1$, and has positive level, so it vanishes. Since $(-1)^{L_0}\psi$ is also a solution, odd levels vanish.

\emph{Gluing.} Let $r=e^{\pi i\tau}$, so $Q=r^2$ and the right side of \eqref{pillowid} is $\langle\psi,r^{L_0}\psi\rangle=\langle v,\mathcal U^\dagger r^{L_0}\,\mathcal Uv\rangle$, where $L_n^\dagger=L_{-n}$. Multiply the operator between the two copies of $v$ on both sides by $r^{-L_0/2}$. This gives
\[
 \exp(-\sum_{n>0}\alpha_n r^n L_{2n})\exp(-\sum_{n>0}\alpha_n r^n L_{-2n}).
\]
At degree $j$ in $r$ the logarithm uses only the central generator and $L_{2i}$ with $|i|\le j$. Factor into negative, zero and central, then positive exponentials. After matching the orders below $j$, split the degree-$j$ logarithmic discrepancy uniquely into these three summands. Commutators with the corrections affect only higher orders. By transposition and uniqueness the outer factors are adjoints. Restoring the dilations gives
\[
 \mathcal U^\dagger r^{L_0}\mathcal U=e^{c\kappa(r)}W^\dagger\rho(r)^{L_0}W,\qquad
 W=\exp\Bigl(\sum_{n>0}w_n(r)L_{2n}\Bigr).
\]
Here $w_n=O(r^{2n})$, $\rho/r=1+O(r)$ and $\kappa(0)=0$. These series are independent of $c$ since the factorization precedes specialization of the central generator. The positive modes kill the vacuum and implement an odd coordinate $g(X)=X+O(X^3)$ by the primary Ward identity. Evaluation at $\pm2$ involves only finitely many terms at each order in $r$. The pairing gives the vacuum block with fields at $\pm g(2)$ and $\pm1/(\rho g(2))$, multiplied by the four local derivative factors, the normalizations of $v$ and the central factor. The second pair uses the inverted coordinate.

\emph{Identifying the coordinate.} Put $J_0(t)=t+t^{-1}$ and $I(t)=1/t$. In the centerless action on primary positions $\mathcal U$ implements $J_0^{-1}$ near infinity. Since inversion reverses the sign and index of the generating vector fields, the transposes of $\mathcal U,W$ implement $I J_0 I,I g^{-1} I$ respectively. Thus for $tt'=1/r$ the coordinate equation is
\[
 g(J_0(t))g(J_0(t'))=1/\rho .
\]
An explicit solution with $X=J_0(t)$ is
\[
 A(t)=X\prod_{j\ge1}\frac{1+r^{4j}X^2/(1-r^{4j})^2}{1+r^{4j-2}X^2/(1-r^{4j-2})^2}.
\]
Its linear coefficient in $X$ is one and the coefficient of $X^{2n+1}$ is $O(r^{2n})$. Up to a scalar unit it equals
\[
 t^{-1}\frac{\Theta(-t^2)}{\Theta(-r^2t^2)},\qquad
 \Theta(u)=(1-u)\prod_{j\ge1}(1-r^{4j}u)(1-r^{4j}/u).
\]
Using $\Theta(1/u)=-u^{-1}\Theta(u)$ shows that $A(t)A(1/(rt))$ is independent of $t$ with leading term $1/r$. Substitution $t=r^{-1/2}T$ for invertible formal $T$ makes the comparison coefficientwise finite. Uniqueness of the centerless factorization identifies $A(t)=g(J_0(t))$. For small positive $r$ this function is invariant under inversion and $t\mapsto r^2t$. Its only poles modulo the period are simple poles at $\pm i/r$. It thus gives a degree-one coordinate on the quotient sphere. Any Möbius transform gives the same block with all local derivative factors included.

Write $t=e^{iw}$. The two caps identify $w$ with $-w$ and with $-w-2\pi\tau$. So the sphere is the quotient of the torus with periods $2\pi,2\pi\tau$ by $w\mapsto-w$, and the fields sit at the fixed points $0,\pi,\pi\tau,\pi+\pi\tau$. A global coordinate is
\[
 x=z\,\mathrm{sn}^2(\theta_3^2w/2),\qquad\text{modulus }\theta_2^2/\theta_3^2,
\]
with values $0,z$ at the corners $w=0,\pi$ of the first cap and $\infty,1$ at $\pi\tau,\pi+\pi\tau$. Near the corners $X\mp2=\mp w^2+\cdots$, with $w$ measured from the corner, and likewise in the second cap. The expansions of $\mathrm{sn}$ at its quarter periods give, in the order $0,\pi,\pi\tau,\pi+\pi\tau$, the derivatives
\[
 \Bigl|\frac{dx}{dX}\Bigr|=\frac{\theta_2^4}4,\quad\frac{\theta_2^4\theta_4^4}{4\theta_3^4},\quad\frac{\theta_3^4}4,\quad\frac{\theta_4^4}4,
\]
with $1/x$ in place of $x$ at the third. Take small positive $r$ and the real branch normalized by the leading coefficient one. The absolute derivatives specify the positive factors in this convention. Equality then holds coefficientwise at degeneration. Their product is $(\theta_2\theta_4)^8/4^4$. The block of fields at $0,z,1,\infty$ is $z^{-2h}B(z)=(\theta_3/\theta_2)^{8h}B(z)$, and the normalization $v_0=|0\rangle$ contributes $4^{2h}$ for each cap. Together,
\[
 \langle\psi,r^{L_0}\psi\rangle=e^{c\kappa}(\theta_3\theta_4)^{8h}B(z).
\]
\emph{The central factor.} Let $h=0$. Then $B=1$, $v=|0\rangle$ and $\psi=\mathcal U|0\rangle$. Realize $M$ for an integer $c\ge2$ in the zero-momentum Fock space of $c$ free bosons. For each current and $n\ge1$ the polynomial $p(X)=t^n+t^{-n}$ gives $\operatorname{Res}_Xp(X)\alpha(X)|0\rangle=0$. Conjugating by $\mathcal U$ gives $(\alpha_n+\alpha_{-n})\psi=0$. So $\psi$ is the product over the currents of $\exp\bigl(-\sum_{n\ge1}\alpha_{-n}^2/2n\bigr)|0\rangle$, whose squared norms have generating series $P_*(Q)^{1/2}$ each. Hence $e^{c\kappa}=P_*(Q)^{c/2}$ for every integer $c\ge2$, and so for all $c$. This proves \eqref{pillowid}. The form on $M$ is positive definite for $c>1$, and $\psi$ is real for real $h$.
\end{proof}
The archive tests \eqref{corner} and \eqref{pillowid} in exact arithmetic through $Q^6$ at six pairs $(c,h)$, most of them not of the form used below.

Now write $m=\lfloor k/2\rfloor$ and assume $0<h<3m/2$. The transformation laws under $S,T$ and the two polynomial identities show that $\Phi=\theta_3^{16h}P(z)$ is modular of weight $8h$ on the full modular group. The degree bound clears denominators and the expansion at infinity is bounded. Put
\[
 g=\frac{(\theta_2\theta_4)^{8h}}{(2\eta^3)^{4k}}f=\frac{\Phi}{2^{4k}\eta^{12k}}.
\]
Replacing $f$ by its vacuum block $z^{-2h}B(z)$ gives, by Proposition~\ref{pillow} with $c=24k$,
\[
 g_{\rm vac}=2^{-4k}Q^{-k/2}\sum_{j\ge0}a_jQ^j,\qquad a_0=1,\quad a_j=\|\psi_{2j}\|^2 .
\]
The first $m+1$ coefficients agree with those of $g$, because $f$ and its vacuum block agree through relative order $z^k$ and $z=O(Q^{1/2})$. For example $\psi_2=4sL_{-2}|0\rangle/c$ and $a_1=8s^2/c$.
\subsection{The forced coefficient}
Put $w=12m+2-8h\ge6$, congruent to two modulo four. Write $E_w=1-C_w\sum_{n\ge1}\sigma_{w-1}(n)Q^n$, with $C_w=2(2\pi)^w/((w-1)!\zeta(w))$. The weight-two form $\Phi E_w/\Delta^m$ has no interior poles. Its constant term must vanish. Substituting the matched coefficients gives
\[
 \sum_{j=0}^m e_j a_{m-j}=0,\qquad \sum e_jQ^j=E_w\prod_{n\ge1}(1-Q^n)^{12(k-2m)} .
\]
In particular for even $k$ one needs $a_m=C_w\sum_{n=1}^m\sigma_{w-1}(n)a_{m-n}$.
\subsection{Comparison by orthogonal projection}
Write $P_*(Q)=\prod_{n\ge1}(1-Q^n)^{-1}$, $A_j=[Q^j]P_*^{c/2}$ and $y=1-32h/c$. We claim
\[
 y^{2j}A_j\le a_j\le U_j=[Q^j](1-Q)P_*^{1+(c-32h)/2}\le A_j .
\]
In any auxiliary positive representation with a chosen vacuum, projection onto its diagonal Virasoro vacuum module commutes with the modes by adjointness. A normalized solution therefore projects to $\psi$. Tensoring solutions adds their central charges and parameters, while squared-norm generating functions multiply.
In two real copies of a Virasoro vacuum module of charge $16h$, take the completed sum of $v\otimes\bar v$ over a real orthonormal homogeneous basis. Transposition exchanges $L_n,L_{-n}$, so this vector has parameter zero. Its squared norm at level $2j$ is the dimension at level $j$ in one copy. In a single free boson with zero momentum take
\[
 b_\epsilon=\exp\left(\epsilon\sum_{n\ge1}\frac{\alpha_{-n}^2}{2n}\right)|0\rangle,\qquad \epsilon=\pm1 .
\]
Then $\alpha_n b_\epsilon=\epsilon\alpha_{-n}b_\epsilon$ for $n>0$. In $L_n-L_{-n}$ the quadratic terms cancel. The contraction at $n/2$ leaves $\epsilon n/4$ for even $n$, zero otherwise. The oscillator binomial series gives squared-norm series $P_*^{1/2}$. Combining the pair with $c-32h$ negative-sign bosons proves the upper bound. Here $2h$ is a positive integer and $32h<c$.
At $h=0$ the vacuum block is constant before transformation, hence $a_j=A_j$. The projection of $c$ negative-sign bosons therefore preserves each norm, so the state already lies in the diagonal module. Reverse $16h$ signs. The new state has the required parameter and its overlap with the original is unchanged by projection. The generating series of overlaps is
\[
 P_*^{c/2}\prod_{n\ge1}\left(\frac{1-Q^n}{1+Q^n}\right)^{8h}
 =P_*^{c/2-16h}P_*(Q^2)^{8h}.
\]
Since $[Q^j]P_*^r$ is a polynomial of degree $j$ in $r$ with nonnegative coefficients by logarithmic expansion, the overlap is at least $y^j A_j$. Cauchy--Schwarz proves the other inequality.
\subsection{A lower bound for a sum of Virasoro modes}
\begin{proposition}
On level $\ell$ of the irreducible Virasoro vacuum module, for $c\ge156$ and $2\le\ell\le c/24$,
\[
 \Omega=\sum_{n\ge1}r_n L_{-n}L_n\ge F(\ell)I,\qquad r_n=n^{-1/2},\qquad F(\ell)=\ell(\ell-1)/2 .
\]
\end{proposition}
\begin{proof}
Write $f(\ell)$ for the least eigenvalue, $f(0)=0$. For a unit minimizing eigenvector $\chi$, set $u_p=\|L_p\chi\|^2$. Then $f=\sum r_pu_p>0$ by absence of positive-level singular vectors. Put $A=\sum_{n,m\ge1}r_nr_m\|L_nL_m\chi\|^2$. All sums truncate by level. Commuting $L_n$ past $L_{-m}$ in the square gives
\[
 f^2=A-\tfrac12\sum_{n,m}r_nr_m(n-m)^2u_{n+m}+\sum_p r_p^2[2p(\ell-p)+c(p^3-p)/12]u_p+T,
\]
\[
 T=2\operatorname{Re}\sum_{m<p}r_pr_m(p+m)\langle L_p\chi,L_{p-m}L_m\chi\rangle .
\]
The negative term comes from symmetrizing the inner product of $L_nL_m\chi$ with $L_mL_n\chi$ and subtracting half the squared norm of their difference. Use $2ab\le\epsilon a^2+b^2/\epsilon$, with $\epsilon=48/c$, to obtain
\[
 T\ge-\epsilon A-\epsilon^{-1}\sum_p r_p^2u_p\sum_{m<p}(p+m)^2r_m/r_{p-m}.
\]
Since $A\ge\sum_p r_pu_pf(\ell-p)$, division by $f$ gives a weighted average lower bound with entries $(1-\epsilon)f(\ell-p)+G_p$. Omit $p=\ell-1$ since level one is empty. Here $G_1=2(\ell-1)$, and for $p\ge2$,
\[
 G_p\ge 2\sqrt p(\ell-p)+p^{5/2}\left[\tfrac c{12}(1-p^{-2})-\tfrac{13\pi c}{768}-\tfrac\pi4\right].
\]
Indeed the normalized sums are bounded by the integrals over $0<x<1$ of $(1+x)^2\sqrt{(1-x)/x}$ and $(1-2x)^2/\sqrt{x(1-x)}$, respectively $13\pi/16$ and $\pi/2$. Use decreasing right sums in the first case and symmetry about the minimum in the second.
For induction compare with $F(\ell)-(1-\epsilon)F(\ell-p)$. At $p=1$ this is $(\ell-1)(1+24(\ell-2)/c)\le G_1$. At $p=2$ subtract $2\sqrt2(\ell-2)$ from this difference. The remainder is convex in $\ell$, with endpoint values $1$ and at most $0.0072c$ at $2,c/24$ respectively, by substitution. Both are below $0.0526c-4.5$, a lower bound for the remaining part of $G_2$. At $p\ge3$ the required difference is at most $(p+1)c/24$, whereas $G_p\ge p^{5/2}(0.0208c-0.79)$. It suffices to compare at $p=3,c=156$ by monotonicity after division by $(p+1)c$.
\end{proof}
For $\ell=2j$ the Ward relation gives
\[
 \|L_n\psi_{2j}\|^2=\sum_{i\ge1}\left[2n(2j-2in)+\tfrac c{12}(n^3-n)\right]a_{j-in}
 +{\bf1}_{2\mid n}s^2n^2\sum_{i\ge1}i\,a_{j-in/2}.
\]
Use zero for negative indices. Indeed $L_n\psi_\ell=L_{-n}\psi_{\ell-2n}+d_n\psi_{\ell-n}$ with $d_n=sn$ for even $n$, zero otherwise. Iterating the mixed inner product gives $\langle\psi_{\ell-2n},L_n\psi_{\ell-n}\rangle=d_n\sum_{i\ge2}\|\psi_{\ell-in}\|^2$. Commuting in the squared first term and iterating in steps of $2n$ gives the displayed multiplicities.
Consequently, for $2\le2j\le c/24$ and $c\ge156$, multiplying by $r_n$ and collecting each drop $N$ gives
\[
 a_j\le\sum_{N=1}^j K_j(N)a_{j-N},
\]
\[
 K_j(N)=\frac{4j\sigma_{1/2}(N)+(c/12)\sigma_{5/2}(N)+c^2 y^2 N\sigma_{1/2}(N)/(4\sqrt2)}{j(2j-1)} .
\]
Here $\sigma_a(N)=\sum_{d\mid N}d^a$, $y=1-32h/c$. We increased $j-N$ to $j$ and dropped a negative central term.
\subsection{Even central-charge index}
Assume $m\ge4$. Write $r=8h$, $w_0=12m+2$, $y=1-r/(12m)$. For $4\le r\le10m$ compare the forced equation with its identity at $h=0$. In the term of index $n$ use $\sigma_{w-1}(n)\ge n^{w-1}$ and $\sigma_{w_0-1}(n)\le n^{w_0-1}\zeta(w_0-1)$. Also
\[
 r\log(m/n)\ge 2(m-n)\log(1/y),
\]
by $\log(m/n)\ge1-n/m$ and $6u\ge-\log(1-u)$ on $0\le u\le5/6$ by concavity. The lower bound on $a_{m-n}$ thus makes the sum strictly larger than $A_m$ if
\[
 R(r)=\prod_{i=0}^{r-1}\frac{12m+1-i}{2\pi m}>
 \frac{\zeta(w)\zeta(w_0-1)}{\zeta(w_0)} .
\]
The right side is below $1.21$. The logarithm of the product is concave in the integer index, so only endpoints matter. At four the product exceeds $1.5^4$. At $r=am$ for $a=9,10$, Stirling bounds on the ratio $(12m+1)!/((12-a)m+1)!$ give
\[
 \log R(am)\ge m[12\log12-(12-a)\log(12-a)-a-a\log(2\pi)]-1/(24m).
\]
The bracket exceeds $0.982$ and $0.053$ respectively. Hence even the latter estimate gives $R(10m)>1.21$ for $m\ge4$.
For $10m<r<12m$ take $m\ge4$. Choose $w'\in\{6,10,14\}$ congruent to $w$ modulo twelve and put $j=m-(w-w')/12$. Then $j\le m$, and $\Phi E_{w'}/\Delta^j$ again has weight two. Its constant term forces
\[
 a_j=C_{w'}\sum_{N=1}^j\sigma_{w'-1}(N)a_{j-N},\qquad (C_6,C_{10},C_{14})=(504,264,24).
\]
Here $2j=x+(w'-2)/6$, $x=c(1-y)/24>5m/3$, so $j\ge4$ and $2j(2j-1)\ge x^2$. The three coefficients in $K_j(N)$ are bounded respectively by $4/7$, $96/(c(1-y)^2)\le0.72$ and $(288/\sqrt2)(y/(1-y))^2<8.2$. Since $\sigma_{1/2}(N)\le N^{3/2}$ and $\sigma_{5/2}(N)\le2N^{5/2}$, we get $K_j(N)<11N^{5/2}<C_{w'}\sigma_{w'-1}(N)$. This contradicts the forced equation since $a_0=1$. The Gram certificate handles $m<4$.
\subsection{Odd central-charge index}
Let $m>100$, $4\le r\le9m$, $c=48m+24$ and $\tau_i=[Q^i]P_*^{-12}$. Put $A'_j=[Q^j]P_*^{24m}$ and $\Lambda=P_*(1/24)^{24}<3$ by $\log P_*(x)\le x/(1-x)^2$. For $1\le j\le m$ the divisor sum convolution in the forced equation gives
\[
 -e_j\ge C_w(1-\epsilon)j^{w-1}-|\tau_j|,\qquad
 \epsilon=\zeta(w-1)\sum_{i\ge1}|\tau_i|e^{-i(w-1)/m}.
\]
Indeed $(1-i/j)^{w-1}\le e^{-i(w-1)/m}$. For $x=e^{-(w-1)/m}$ the absolute sum without the zeta factor is at most $\exp(12x/(1-x))-1$ by majorizing the product with plus signs. Thus $\epsilon<0.031$ for $r\le6m$ and $\epsilon<0.88$ throughout, using $w-1\ge3m+1$.
The logarithmic derivative recurrence $nA_n=(c/2)\sum_{i=1}^n\sigma_1(i)A_{n-i}$ gives $A_{n-1}\le A_n/24$ through $n=m$, also for $A'$. Thus
\[
 \sum_{j=0}^m|\tau_j|a_{m-j}\le\sqrt\Lambda A_m\le\Lambda A'_m,
\]
using $P_*^{12}$ to majorize the absolute coefficients and then to pass from $A'$ to $A$. Compare with the even identity for $A'_m$ as before. Since $y\ge1-r/(12m)$ and $A_j\ge A'_j$, it suffices that $R(r)$ exceed the preceding zeta ratio multiplied by $\Lambda/(1-\epsilon)$. For $r\le6m$ the target is below four. Here $R$ increases from $r=4$ until the factors fall below one, and $R(6m)\ge R(9m)$ since all factors after $6m$ are below one. For $6m<r\le9m$ the target is below 31 and $R(r)\ge R(9m)$. The preceding product estimates settle both cases.
\subsection{Odd indices near the edge}
For odd $k>10001$, suppose $r>9m$ and $U=w+5=6k+1-r$ satisfies $U+U^{1/3}\ge2\pi\sqrt k$. Let $T$ be the positive root of $T+T^{1/3}=2\pi\sqrt k$ and choose the least $w'\equiv w\bmod12$ with $w'+5\ge T$. Put
\[
 J=m-(w-w')/12,\qquad \nu=w'+5,\qquad 600<T\le\nu<T+12 .
\]
Then $J\le m$. Write $e(t)=\exp(2\pi it)$ and $\chi$ for the character of $\eta^{12}$, with $\chi(S)=\chi(T)=-1$. Use the absolutely convergent Poincaré series
\[
 \mathcal P=\sum_{\gamma\in\Gamma_\infty\backslash SL_2(\mathbb Z)}
 \chi(\gamma)^{-1}\big(e(\tau/2)|_{\nu+1}\gamma\big)
 =Q^{1/2}\sum_{N\ge0}e_N Q^N .
\]
The stabilizer includes the central sign. The positive seed gives a cusp form, and $\mathcal P/\eta^{12}$ is holomorphic of weight $w'$. Applying the weight-two constant-term argument to $\Phi\mathcal P/(\eta^{12}\Delta^J)$ yields $\sum_{N=0}^J e_N a_{J-N}=0$.
For clarity the Fourier formula here is
\[
 e_N={\bf1}_{N=0}+2\pi(2N+1)^{\nu/2}\sum_{q\ge1}\frac{S_q(N)}q J_\nu(z_N/q),\qquad z_N=2\pi\sqrt{2N+1}.
\]
For each invertible $d\bmod q$ take $ad-bq=1$. Sum $\chi(\gamma)^{-1} e((a/2+(N+1/2)d)/q)$ over these choices, where $\gamma$ has rows $(a,b),(q,d)$. This defines $S_q(N)$ independently of lifts. Indeed grouping the translates of each bottom row unfolds the Fourier integral to a horizontal line. Using $\gamma\tau=a/q-1/(q(q\tau+d))$, expand the second exponential and integrate each inverse power against frequency $N+1/2$. The transform of $u^{-l}$ is $(-2\pi i)^l(N+1/2)^{l-1}/(l-1)!$ on this line. Resummation gives the Bessel series above, since $\nu+1$ is divisible by four. Thus $S_1=-1$ from $S$, $|S_q|\le q$, and pairing opposite residues gives reality.
For $N\le J$ we have $z_N\le\nu+\nu^{1/3}$. For $0<z<\nu$ the Bessel equation in the form $(zJ_\nu')'=(\nu^2/z-z)J_\nu$ shows positivity and increase starting at zero. The classical product \cite[Eq. (10.21.15)]{r16} over positive zeros $j_{\nu,i}$ and comparison of the quadratic coefficient give $\sum_i j_{\nu,i}^{-2}=1/(4(\nu+1))$. Hence
\[
 \frac{(z/2)^\nu}{\nu!}\exp\left(-\frac{\lambda z^2}{4(\nu+1)}\right)
 \le J_\nu(z)\le\frac{(z/2)^\nu}{\nu!},\qquad
 \lambda=\frac{-\log(1-z^2/\nu^2)}{z^2/\nu^2}.
\]
This uses monotonicity of $-\log(1-u)/u$ and $j_{\nu,i}>\nu$. We need positivity a short distance past $\nu$. Write $Y(z)=\sqrt z J_\nu(z)$. On $[\nu,\nu+\nu^{1/3}]$ the equation is $Y''+qY=0$ with $q=1-(\nu^2-1/4)/z^2\le2.01\nu^{-2/3}$. Since $Y(\nu),Y'(\nu)>0$, comparison with the cosine of frequency $\sqrt{2.01}\nu^{-1/3}$ gives $Y(z)\ge Y(\nu)\cos(\sqrt{2.01})$ there. Indeed the variation-of-constants remainder has nonnegative sine kernel and source $(2.01\nu^{-2/3}-q)Y$ up to a first zero, ruling out such a zero. Thus $J_\nu(z)\ge0.1J_\nu(\min(z,0.9\nu))$ on the entire required interval.
Write $z_*=\min(z,0.9\nu)$. For moduli at least two all arguments are below $\nu$. Dividing their absolute sum by $J_\nu(z)$ and using $\sum_{q\ge2}q^{-\nu}\le2^{1-\nu}$ gives at most
\[
 20\left(\frac{1.015}{1.8}\,0.19^{-1/4}\right)^\nu<10^{-10}.
\]
Here $z/z_*\le1.015/0.9$ and the product penalty at $z_*$ is at most $-\nu\log(0.19)/4$. At zero index the upper estimate at $2\pi$ gives $|e_0-1|<0.001$. Consequently
\[
 a_J=\sum_{N=1}^J H_N a_{J-N},\qquad H_N=-e_N/e_0\ge 0.099\cdot2\pi(2N+1)^{\nu/2}J_\nu(\min(z_N,0.9\nu))>0.
\]
Let $N_0=\lceil1.2\nu/(2\pi)\rceil$. For $J-N_0<j\le J$ we have $j>0.62m$, since $J=(r+\nu-7)/12$ and $\nu<1.11m$. Also $c/m<48.24$ and $y<(3m+6)/(12m+6)<0.254$. Substituting into the coefficient bound, using $\sigma_{1/2}(N)\le N^{3/2}$ and $\sigma_{5/2}(N)\le2N^{5/2}$, gives $K_j(N)<35N^{5/2}$. Moreover
\[
 35\sum_{N\ge1}N^{5/2}e^{-4N}<1,
\]
by bounding $e^{-4}<1/54$, separating the first two terms and using $N^3$ thereafter. Thus the total product weight of paths with partial drop $d<N_0$ is at most $e^{4d}$ by induction. Stop at the first drop reaching or passing $N_0$. Summing over the preceding drop gives
\[
 a_J\le\sum_{N=N_0}^J 35N_0e^{4N_0}N^{5/2}a_{J-N}.
\]
At $N_0$, $2N_0+1\le1.2\nu/\pi+3$, so $z_{N_0}^2/\nu^2<0.17$ and $\lambda<1.1$. The penalty $\lambda z_{N_0}^2/(4(\nu+1))$ is less than $4.5$. Stirling and $\pi(2N_0+1)\ge1.2\nu$ give a logarithm of the displayed lower bound for $H_{N_0}$ at least
\[
 1.18\nu-\tfrac12\log(2\pi\nu)-7>0.77\nu+8.1+\tfrac72\log(0.2\nu+1)
 \ge\log(35N_0^{7/2}e^{4N_0}).
\]
The middle inequality holds at $600$ and its margin is increasing. The explicit Bessel lower bound $0.099\cdot2\pi(2N+1)^{\nu/2}J_\nu(\min(z_N,0.9\nu))$ divided by $N^{5/2}$ increases up to $J$. No monotonicity of the error term is necessary. This contradicts the stopped sum since $a_0=1$. This excludes the assumed range.
\subsection{An arithmetic obstruction from the vacuum determinant}
For odd $k$, put $n=k-1=2m$ and $d=2h<3m$. We give a second approach to crossing that does not use pillow sewing or elliptic recursion. Write $B(z)=1+\sum_{i>0}B_i z^i$ for the reduced vacuum block. Crossing requires its terms through degree $n$ to lie in the span of
\[
 b_j(z)=z^{2j}(1-z+z^2)^{d-3j}(1-z)^{2j-d},\qquad 0\le3j\le d .
\]
Their distinct leading powers have coefficient one. We test this requirement by detecting a prime in the denominators at the last few levels.
Choose coprime $2\le u<v$, $N=(u-1)(v-1)\le n$, and put $c_*=13-6(v/u+u/v)$. Choose a prime $p>2k$ dividing
\[
 D=(24k-13)uv+6(u^2+v^2)
\]
exactly once. Require that among $a,b\ge1$ with $ab\le n$ the congruence
\[
 va-ub\equiv\pm(v-u)\pmod p
\]
has only the pairs $(1,1),(u-1,v-1)$. Finally require
\[
 2uvd\not\equiv(va-ub)^2-(v-u)^2\pmod p\qquad(1\le a<u,\ 1\le b<v).
\]
All reductions below use rational numbers with denominator prime to $p$.
\begin{proposition}
Under these tests, $B_i$ is integral at $p$ for $i<N$, and $pB_N$ is a unit. Thus $d<3N/2$ is impossible. For larger $d$, assume the Verma Gram matrices at charge $24k$ and internal weight $N$ are invertible modulo $p$ through level $n-N$. Then $pB$ through degree $n$, reduced modulo $p$, is a nonzero scalar times $z^N$ times the reduced block of internal weight $N$. Failure of this latter shifted series to lie in the displayed span modulo $p$ also excludes $d$.
\end{proposition}
\begin{proof}
Let $G_l(C)$ be the vacuum Gram matrix at level $l$ in the ordered basis of parts at least two, with vacuum norm one. Use $P(l)$ for the partition number, zero for negative arguments. We first prove
\[
 v_p(\det G_l(24k))\le P(l-N),\qquad l\le n .
\]
Use the Kac determinant formula \cite{r17} for the Verma matrix at highest weight $H$. Write $C=13-6(t+t^{-1})$ and $H_{a,b}=((at-b)^2-(t-1)^2)/(4t)$. The determinant is a constant times the product of $(H-H_{a,b})^{P(l-ab)}$. The constant is a unit here. Indeed rescaling modes by $H^{-1/2}$ at large $H$ leaves independent oscillators with contractions $2j$, giving leading determinant the product over partitions of $\prod_j(2j)^{m_j}m_j!$ for multiplicities $m_j$. All primes in this constant are at most $l$ or two.
The coefficient of $H^{P(l-1)}$ at zero is $\det G_l(C)$ times $2^{P(l-1)}$ times the weight-one Verma determinant at level $l-1$. To see this, order the words ending in $L_{-1}$ last. Their rows and columns vanish at zero. Their block divided by $2H$ at zero is the form on descendants of a normalized weight-one highest vector, by contravariance and $L_1L_{-1}|H\rangle=2H|H\rangle$. Cross blocks only affect higher orders. At $C=24k$ the weight-one determinant is integral at $p$.
The root $t=v/u$ at $C=c_*$ lifts at $C=24k$ to a $p$-adic unit congruent to $v/u$ with difference of valuation one. Indeed $v\pm u$ are nonzero modulo $p$, so the derivative is a unit, and $24k-c_*=D/(uv)$. After removing the $(1,1)$ factor, isolation leaves only $H_{u-1,v-1}$ with positive valuation. Its zero is simple since the two linear factors in the numerator are distinct there and their relevant slope is $u$. This proves the claimed bound.
At $C=c_*$ the minimal model has a vacuum singular vector $S$ at level $N$ in the quotient by $L_{-1}|0\rangle$ \cite{r18}. Choose rational coefficients and scale to be integral at $p$ with at least one unit. Its reduction is nonzero and singular. Its coefficient of $L_{-2}^{N/2}$ is a unit. Indeed take its nonzero component of greatest word length in the associated commutative polynomial algebra on the symbols $x_j$ of $L_{-j}$, $j\ge2$. If $r>2$ is the largest part occurring there, the length-preserving action of $L_{r-2}$ is $(2r-2)x_2\partial_{x_r}$. This cannot kill that component since $p>2k$. Thus only twos occur at greatest length. Normalize their coefficient to one.
For a word of weight $l$ the Ward functional is
\[
 R_h(i_1,\ldots,i_s)=\prod_{j=1}^s\left((i_j-1)h+\sum_{a>j}i_a\right).
\]
Consequently $R_h(S)$ is monic of degree $N/2$. In characteristic zero it vanishes at each minimal-model highest weight $((va-ub)^2-(v-u)^2)/(4uv)$ in the rectangle above, because the vacuum null field acts as zero on every simple module. Equivalently, the Ward functional pairs the singular vector with the two external primaries, or evaluates its zero mode after moving it from infinity by inversion. The $N/2$ distinct weights \cite{r18} exhaust the degree. This proves the product formula before reduction, including multiplicities after reduction. The last congruence test therefore makes $R_h(S)$ a unit.
At charge $24k$ the same word combination reduces to a radical vector of $G_N$. The determinant bound at $N$ is one, so this radical is one-dimensional and $\langle S,S\rangle=p\alpha$ with $\alpha$ a unit. Indeed in a basis beginning with $S$ the first row and column are divisible by $p$ and the determinant has valuation exactly one. Hence $B_N=R_h^tG_N^{-1}R_h$ has a simple pole with $pB_N\equiv R_h(S)^2/\alpha$.
At level $N+l$ take the $P(l)$ descendants $L_{-I}S$. They are in the radical modulo $p$. Their Gram matrix divided by $p$ reduces to $\alpha$ times the weight-$N$ Verma matrix. To verify this, commute to normal order. A positive mode applied to $S$ gives a multiple of $p$, so terms with nonempty positive and negative strings contribute multiples of $p^2$. Only the scalar commutations remain. Invertibility implies these descendants are independent modulo $p$, since a combination divisible by $p$ pairs with each descendant in $p^2$. The determinant bound makes them the entire radical. In an extended basis the complement is nonsingular modulo $p$, and the cross blocks are multiples of $p$. The inverse after multiplication by $p$ therefore reduces to the inverse of the divided descendant block and zero elsewhere. The Ward functional on these words factors as $R_h(S)$ times the same product with $N$ added inside every factor. This is the asserted shifted block formula.
Finally, if $B$ were in the rational span through degree $n$, the triangular leading terms would successively give coefficients integral at $p$ for $pB$ through each tested pivot. When $d<3N/2$ all pivots precede $N$, and all these scaled coefficients vanish modulo $p$, contradicting the unit at $N$. Otherwise reduce through degree $n$ and apply the shifted test.
\end{proof}
\subsection{Finite certificate and remaining question}
For example $k=19$ has $n=18$. The triple $(u,v,p)=(3,10,83)$ excludes every $1\le d\le26$ except $4,20,21$. The triple $(4,7,6397)$ has only the exception $5$. Together they exclude the entire range.
The program \texttt{verify\_odd\_full.py} starts with every $1\le d<3m$ and tries $N=n-2s$ in decreasing order, factoring $N$ to obtain the possible pairs. For the residue test it solves the congruence for $a$ for each $b$, forms the rectangle of forbidden residues for $d$, and uses direct Gram elimination on the surviving high degrees. The identity
\[
 b_j(z)=z^{2j}\sum_{i=0}^{d-3j}\frac{(d-3j)!}{i!(d-3j-i)!}z^{2i}(1-z)^{-j-i}
\]
gives the triangular subtraction. No division by a singular matrix is allowed. For odd $19\le k\le10001$ the computation covers $37{,}502{,}400$ pairs. The counts below are by the last drop needed at each index.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Drop $n-N$&0&2&4&6\\
\midrule
Indices completed&3765&1121&103&3\\
\bottomrule
\end{tabular}
\end{center}
Only $79,9279,9583$ need drop six. Through $k=18$ use the direct Gram calculation at the start of this section. The separate replay transposes the congruence search, contracts the descendant forms over the rationals before reduction, and matches the numerator polynomial directly. It reproduces all exclusions, with $1079$ high-degree residue tests. The odd finite exclusion uses neither projected pillow sewing nor the elliptic recursion. The separate recursion calculations \cite{r13,r14} serve as cross-checks. Section 8 gives an even shorter route to the Monster application.
For odd $k>10001$ the analytic proof leaves those $d<3m$ with $U+U^{1/3}<2\pi\sqrt k$, where $U=6k+1-4d$. The arithmetic proposition applies there without an upper cutoff, but we have no proof of coverage for every such pair. At $h=3m/2$ the polynomial basis in Section 4 starts in successive degrees $0,2,\ldots,2m$. Its coefficients can therefore match all even terms. The first remaining difference cannot have odd degree since the reduced block and reduced crossing ansatz are invariant under $z\mapsto z/(z-1)$ by exchange of the identical external fields in the vacuum channel. Thus sharpness refers only to the truncated crossing equations. It makes no existence claim.

\section{Trace bounds}

\emph{Proof of Theorem 1.2.} By Section 3 every involution through $k=17$ is non-anomalous. For the non-anomalous calculation take $k\le30$. By Theorem 1.1 the only possible polar primaries have $\tfrac32\lfloor k/2\rfloor\le h<k$. Each has a positive cost in (1) and a positive contribution to $a_g$. Maximising over the budget gives the table. The least trace comes from the case with no twisted state below weight $k$. 

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$k$&$c$&$D_k$&least $a_g$&largest $a_g$&ratio\\
\midrule
1&24&196,884&276&4,372&2.2e-02\\
2&48&42,987,520&-4,096&0&9.5e-05\\
3&72&2,593,096,794&33,882&3,724,378&1.4e-03\\
4&96&81,026,609,428&-200,428&196,884&2.5e-06\\
5&120&1,668,649,484,198&950,182&260,079,526&1.6e-04\\
6&144&25,595,802,494,318&-3,857,042&4,113,774&1.6e-07\\
7&168&314,351,227,693,965&13,953,933&850,164,621&2.7e-06\\
8&192&3,239,272,571,639,060&-46,099,180&558,535,956&1.7e-07\\
9&216&28,929,577,704,547,857&141,354,513&23,910,802,961&8.3e-07\\
10&240&229,253,150,061,482,145&-407,252,831&1,683,263,649&7.3e-09\\
\bottomrule
\end{tabular}
\end{center}

The table gives the extremes of the relaxed budget calculation. The ratio is the larger absolute endpoint divided by $D_k$, rounded to two significant figures. The verifier continues the non-anomalous calculation through $k=30$, with endpoint ratio below $6.55\times10^{-14}$. For $k=1$ the two values $276$ and $4372$ both occur, for the Monster classes $2B$ and $2A$.
For the exponential estimate use \cite[Sections 4 and 5]{r15}. Put $b=2\pi/\sqrt6$ and $B=5b$. Each twisted primary contributes at most $O(e^{B\sqrt M})$ in the coefficient estimate, with $M=k-h\ge0$. From the gap $M\le k/4+(\pi/4)\sqrt k$. The weighted primary sum with exponent $b$ is $O(k^{-1/2}e^{b\sqrt k})$, so extracting the maximum of $e^{(B-b)\sqrt M}$ and using $\sqrt M\le\sqrt k/2+\pi/4$ bounds the twisted contribution by $O(k^{-1/2}e^{3b\sqrt k})$. The untwisted error has rate at most $\sqrt{b^2+4\pi^2}<3b$ and $D_k\asymp k^{-1/2}e^{B\sqrt k}$. This gives the normalized bound with $\delta=2b=4\pi/\sqrt6$. Under the hypotheses of \cite{r15} anomalous involutions separately satisfy $|a_g|\le D_k^{1/2+o(1)}$ and require even $k$. Thus under the combined assumptions both phases have exponential suppression.
\emph{Corollary 5.1.} For $2\le k\le17$ each eigenspace of an involution at weight $k+1$ has between $49.9\%$ and $50.1\%$ of the dimension. In particular every involution acts nontrivially there.

Consequently a finite simple group $G$ cannot act on $V$ if some class of involutions $z$ satisfies $\chi(z)/\chi(1)\ge0.0015$ for every irreducible $\chi$ of $G$ with $\chi(1)\le D_k$.

\section{The Monster}

\emph{Proof of Theorem 1.3 for $2\le k\le8$, $k\ne3$.} A nontrivial action is faithful. The space of weight $k+1$ is a sum of irreducibles of degree at most $D_k$. Let $r_k$ be the least value of $\chi(2A)/\chi(1)$ among them. The $2A$ trace is then at least $r_kD_k$. The table shows that this exceeds the largest trace allowed by Theorem 1.2.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$c$&degrees&lower bound&upper bound\\
\midrule
48&3&185,466&0\\
96&6&37,183,476&196,884\\
120&7&306,849,396&260,079,526\\
144&8&2,223,887,341&4,113,774\\
168&12&4,648,822,018&850,164,621\\
192&15&28,300,045,754&558,535,956\\
\bottomrule
\end{tabular}
\end{center}

\emph{Proof for $k=3$.} Here $D_3=2593096794$, and the degrees $1$, $196883$, $21296876$, $842609326$ fit, with multiplicities $m_1,\dots,m_4$. Their $2A$ traces are $1$, $4371$, $91884$, $1139374$. By Section 3, $a_{2A}=33882+4096y$. The possible primaries have $h=\tfrac32,2,\tfrac52$. They add $901,48,1$ to $y$ and cost $120,25,24$ out of $B_3=121$. So $y=901$ or $y\le192$. The least ratio is $1139374/842609326$, which forces $y\ge848$. Hence $y=901$ and $a_{2A}=3724378$.

If $m_4\le2$, the remaining dimension is at least $907878142$, and its trace is at least $91884/21296876$ of that. This exceeds the trace left over, so $m_4=3$. Subtracting the two remaining equations gives $47m_2+5177m_3=15860$. The only solution is $m_2=7$, $m_3=3$, and then $m_1=7$. So the module is

\[
7\cdot\mathbf{1}+7\cdot\mathbf{196883}+3\cdot\mathbf{21296876}+3\cdot\mathbf{842609326}.
\]

The values of these characters on class $3C$ are $1,-1,248,-248$, so the trace at $3C$ is $0$. For an element of order $3$ with $k=3$, the two nontrivial phases are impossible, because their budgets are $\tfrac{16}3$ and $\tfrac79$ while all costs are integers. In the trivial phase, every twisted state changes the trace by a multiple of $729$, and

\[
a_g\equiv-675\pmod{729}.
\]

Since $0\not\equiv-675$, this is a contradiction.

\emph{Proof for $k=9,10$.} The only negative $2A$ rows that fit are a conjugate pair with degree $M=8980616927734375$ and trace $u=-2720265625$ \cite{r9}. The rows exchange conjugate values in $\mathbb Q(\sqrt{-23})$. The normalized invariant pairing on $V$ is preserved by automorphisms and restricts nondegenerately to each weight space by self-adjointness of $L_0$. Thus both occur with the same multiplicity $n$. Put $r=D_k-2nM$. The lower bound is
\[
 2nu+r\min_{\chi(1)\le r,\ \chi(2A)>0}\frac{\chi(2A)}{\chi(1)}.
\]
The next omitted degree is $251098487132187500>D_{10}$. Using the rows MONSTER and NEXT of the verifier gives the following minima, rounded down.
\begin{center}
\begin{tabular}{rrrrr}
$k$ & Range of $n$ & Minimizer & Lower bound & Upper bound\\
9&0 to 1&1&90,384,881,990&23,910,802,961\\
10&0 to 12&12&54,564,532,420&1,683,263,649\\
\end{tabular}
\end{center}
This proves the two remaining exclusions. At $k=9$ allowing three negative constituents in total would lower this estimate to $9205065853$ after rounding, below the cap.

\section{The order-three calculation}
For $g$ in Monster class $3C$, put $t=(\eta(\tau)/\eta(3\tau))^{12}$ and $D=729/t$. The twisted cusp parameter is $x=q^{1/3}$. Assuming the usual cyclic orbifold multiplier, there are three phases. The genus-zero coordinate $D$ has a simple pole at the twisted cusp. The elliptic point is $D=-27$, as seen from $j=(t+27)(t+243)^3/t^3$. Hence $(D+27)^{s/3}$ for $s=0,1,2$ gives the three characters trivial on $T$ with the respective twisted-cusp phases. The quotient by this factor is Laurent in $D$ because the matching elliptic transformation forces vanishing to order at least $s$ in an upstairs local parameter. Equivalently use the presentation generated by $T$ and $ST^3S$ modulo sign.

Matching $q^{-3}+q^{-1}+1$ gives the nonpositive powers of $D$ in this quotient as $3^{-s}P_s(t)$, with
\[
P_0=t^3+36t^2+271t+25,\quad
P_1=t^3+27t^2+109t+16,\quad
P_2=t^3+18t^2+28t+7.
\]
At the twisted cusp $D=x^{-1}u(x)$ where $u=\prod(1-x^n)^{12}/(1-x^{3n})^{12}$. The series $(u+27x)^{s/3}$ has integral coefficients by extracting the cube power of $u$ and using the binomial expansion with factor 27. Thus, by triangularity from the most polar term, positive powers of $D$ have integral coefficients in the quotient. Their contribution at $x^{-s/3}$ is integral. The remaining contribution is $P_s(0)/3^s$, excluding $s=1,2$. In phase zero the coefficient at $q$ of $P_0$ is $-675$ and positive powers change it by multiples of 729. The sole $2A$ solution $(7,7,3,3)$ has $3C$ trace zero, incompatible with $54\bmod729$.

Gaiotto \cite{r3}, after Eq. (15), considered a possible $k=3$ spectrum containing twist fields of weights $3/2$ and $2$. Counting their descendants already costs $120+25>121$ in (1). The order-three test closes the remaining case under Section 2 alone.
\subsection{A conditional second argument at central charge 72}
There is another way to interpret the surviving $2A$ trace. This argument additionally requires the resulting extension and action to satisfy the unitary and orbifold hypotheses of \cite{r11}. We retain the order-three proof because Section 2 alone does not supply all those inputs.
Let $z$ be the involution, $A=V^z$ and $X$ the half-integral constituent of the twisted module. The cost $120$ leaves only one unit, too little for any other polar primary. Thus there is a unique weight-$3/2$ vector up to scale, and only its derivative at weight $5/2$. The non-anomalous fusion group is the Klein four group with one object of twist $-1$, namely $X$. By the extension correspondence $A\oplus X$ is a superalgebra. In the pointed category the objects local with respect to $X$ are just $A,X$, giving a single untwisted orbit.
The invariant pairing on the lowest line is nondegenerate. Normalize its generator $G$ so that its self-product has leading coefficient $2c/3$. As $A_1=0$ and $A_2$ consists of the stress tensor, the Ward identity fixes the remaining singular term to $2T/(z_1-z_2)$. Thus $G$ generates the superconformal algebra. The space $A_3$ is the vacuum derivative line. With $x=q^{1/2}$ the NS character begins
\[
 x^{-6}+x^{-3}+x^{-2}+x^{-1}+1+O(x).
\]
This is the unshifted character of \cite{r11} by boundedness at the Ramond cusp and uniqueness after matching the constant. Independently the weight-four dimension is $(2593096794+3724378)/2=1298410586$.
The Monster centralizer $2.\mathbb B$ \cite{r9} acts on $A$ through $\mathbb B$. Its kernel on $A$ is precisely $\langle z\rangle$, since an element fixing $A$ acts by a scalar on the irreducible negative eigenspace of $V$, and preservation of the product forces that scalar to square to one. Each induced automorphism preserves the isomorphism class of $X$ by its unique twist. Choose an intertwining lift on $X$. The product of two odd vectors is preserved up to a nonzero scalar by the one-dimensional fusion space. Rescale the lift by a square root to remove the scalar. Of the two lifts exactly one fixes $G$, by the vacuum coefficient of its square. Uniqueness gives the group law. This yields a faithful supersymmetry-preserving Baby Monster action, excluded by \cite{r11} under the additional assumptions above.

\section{A shorter certificate for the Monster}
Put $m=2h$. After division by $(1-z)^{2h}$ each column starts at $z^{2b}$ with coefficient one. Match the even coefficients successively, then test the very next even coefficient at level $2+2\lfloor m/3\rfloor$. A single nonzero residual proves inconsistency. For the first seven exclusions the following deliberately weaker gaps suffice.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$k$&Required $h$ at least&Highest level tested&Upper limit on $2A$ trace with this gap\\
\midrule
2&3/2&2&0\\
3&3/2&2&3724378\\
4&5/2&4&196884\\
5&3&4&260079526\\
6&7/2&6&371254638\\
7&9/2&6&850164621\\
8&9/2&6&15852905748\\
\bottomrule
\end{tabular}
\end{center}

The reduced verifier computes each residual over the rationals using the Virasoro commutator on unreordered words. At level six the vacuum basis is $(6),(4,2),(3,3),(2,2,2)$. For example the $h=4$ residual is $-68/104185$ at $k=7$ and $1009/270398$ at $k=8$. A uniform sign argument for all $k$ would have to address this change. The character entries in \cite{r9} are external inputs. The weaker bounds suffice because for $k\ne3$ they are still below the minimum trace ratio times the dimension. The stronger trace theorem through $k=17$ still uses the higher-level calculation.

For a partition $p$ of level $n$ into parts at least two, use the vector $L_{-p_1}\cdots L_{-p_r}|0\rangle$. With $G_n$ the Gram matrix of these vectors, the normalized vacuum coefficient is $w^tG_n^{-1}w$, where the Ward identity gives
\[
w_p=\prod_{i=1}^r\left((p_i-1)h+\sum_{j>i}p_j\right).
\]
The full script uses modular elimination and checks invertibility at each level. The short script works over the rationals. These statements concern the linear systems, independently of any realization of the spectra.

\section{Congruences and the limit of the character test}
\emph{Proposition.} Put $C_p=p^{12/(p-1)}$ for $p=2,3,5,7,13$, respectively $4096,729,125,49,13$. For a type-zero element of one of these orders, with all generator traces equal as series, we have at every weight $n>k$
\[
 \operatorname{Tr}(g|V_n)\equiv\dim V_n\pmod{C_p}.
\]
Without equality of the generator series the congruence holds after summing both sides over all generators. If none of the corresponding twisted sectors has a pole, the moduli improve respectively to $2^{16},3^9,5^5,7^4,13^2$.

\emph{Proof.} Let $H=\sum_{a=1}^{p-1} F_{g^a}$. Type zero gives exact covariance, so $H$ is invariant under $\Gamma_0(p)$ even when individual generators are permuted. Its coefficients are integers by averaging, and the coefficients at the other cusp are sums of twisted dimensions. Write
\[
 t=(\eta(p\tau)/\eta(\tau))^{24/(p-1)},\qquad D=C_pt.
\]
The eta quotient criterion gives trivial character (both weighted exponent sums are multiples of 24 and the level product is a square). This unit has a simple zero at infinity and a simple pole at zero by eta inversion, so it is a coordinate. Thus $H$ and $(p-1)Z$ are Laurent polynomials. Their nonpositive parts agree by extremality, since $t=q+O(q^2)$. At zero, $D(-1/\tau)$ starts with $x^{-1}$ and has integral coefficients in $x=q^{1/p}$. Successive cancellation of polar terms expresses the positive part of either polynomial in $D$ with integer coefficients. This proves the summed assertion. Equal generator traces are then rational algebraic integers, and $p-1$ is invertible modulo $C_p$.

For the stronger assertion the positive part of $H$ vanishes. In $j=R_p(t)/t$ one has
\[
 R_2=(1+256t)^3,\quad R_3=(1+27t)(1+243t)^3,\quad R_5=(1+250t+3125t^2)^3,
\]
\[
 R_7=(1+13t+49t^2)(1+245t+2401t^2)^3,
\]
\[
 R_{13}=(1+5t+13t^2)(1+247t+3380t^2+15379t^3+28561t^4)^3.
\]
These identities follow by matching through $q^p$, since the pole orders at infinity and zero are at most one and $p$. The coefficients of $t^j$ for $j\ge2$ in $R_p$ are divisible by the stated stronger modulus. Reducing $Z\in\mathbb Z[j]$ therefore leaves only nonpositive powers of $t$. This proves the claim. The trivial action passes all dimension congruences, so a numerical bound is essential.

\subsection{An integral witness at central charge 264}
The following multiplicities give dimension $1640814144335702490$. The paired degree has the displayed multiplicity on each constituent.
\begin{center}
\begin{tabular}{rrrr}
Degree & Copies & Degree & Copies\\
1&5529918603&36173193327999&1\\
196883&74782&190292345709543&4\\
21296876&8565&1109944460516150&12\\
842609326&145&15178147608537368&1\\
293553734298&5&8980616927734375&83\\
3879214937598&4&60359800576579350&2\\
\end{tabular}
\end{center}
For the classes $2A,2B,3A,3B,3C,5A,5B,7A,7B,13A,13B$, the arrays MOD11 and TW11 in the verifier give the character columns and the separate twisted primary multiplicities. They reproduce each trace with nonnegative remaining constant term, taking trivial phase separately and imposing $h\ge15/2$ at order two and $h\ge22/3$ otherwise. The latter cutoff is an extra test. These data impose no common twisted operator products, no higher untwisted levels and no compatibility with other element orders.

\subsection{Why the eleven tests eventually admit modules}
For each of these rational classes take the unique polynomial in $t^{-1}$ matching the vacuum through the constant. Write $b_k$ for its trace at $q$ and $B_k$ for its twisted constant. The former is $o(D_k)$ by the differential estimate in Section 5 of \cite{r15}. Indeed one can use $-q\,d(t^{-1})/dq$ on $\Gamma_0(p)$, with principal part $q^{-1}$ and zero constant at both cusps. The product differential has no residue at zero. Its residue at infinity expresses $b_k$ as a vacuum convolution with exponential rate at most
\[
 \sqrt{(2\pi/\sqrt6)^2+(4\pi/p)^2}<10\pi/\sqrt6
\]
in $\sqrt k$, since a translate of the pole has denominator at least $p$ away from infinity. This estimate uses only the polynomial and requires no actual group action.

For $v_i=p(i)-p(i-1)$ with $v_0=1$, the residue theorem against $pE_2(p\tau)-E_2(\tau)$ gives
\[
 B_k=v_k+\frac{24}{p-1}\sum_{j=1}^k v_{k-j}\bigl(\sigma_1(j)-p\sigma_1(j/p)\bigr),
\]
where nonintegral arguments contribute zero. Indeed the transformed constant is $1/p-1$ and the width is $p$. In particular $B_k$ tends to infinity. Adding $yD$ realizes trace $b_k+C_py$ with $y$ primaries at $k-1/p$ and cost $24y/(p-1)$ at the constant. Their descendants are above threshold. Thus the allowed progression has unbounded length, and $D_k-b_k$ is divisible by $C_p$ by the coordinate proof above.

Start with the constant character $D_k$. For a rational class $K$, the function $|C(g)|1_K$ for $g\in K$ is a generalized character by character orthogonality and integrality of rational character values. Subtract multiples in steps of $\operatorname{lcm}(|C(g)|,C_p)$ on each tested class to land in the first such interval starting at $b_k$. For sufficiently large $k$ it contains a permitted value congruent to $D_k$ modulo the step. On other nonidentity classes use the union of each Galois orbit of classes and step $|C(g)|$. The coefficients are integral by the same argument applied to the full Galois sum. Reduce those values to $[0,|C(g)|)$. The resulting rational generalized character is self-dual. In its inner product with any irreducible $\chi$, the identity contributes $D_k\chi(1)/|\mathbb M|$ and all other terms together give $o(D_k)$. Finiteness now gives positive multiplicities simultaneously. This proves eventual feasibility only for these separate first-level tests.

\section{The two involution cases at central charge 48}
Here assume the indicated local extensions exist with compatible unitary real forms. Write $A=V^g$, and denote the half-integral and integral twisted parts by $X,Y$. With $J=j-744$ and $t=(\eta(\tau)/\eta(2\tau))^{24}$ the two possibilities from Section 3 are
\begin{center}
\begin{tabular}{rrrr}
$a_g$ & $F_g$ & Twisted counts at $3/2,2,5/2$ & $\dim(A\oplus Y)_2$\\
0&$J(2\tau)+1$&$1,1,196884$&2\\
$-4096$&$t^2+48t+25$&$0,25,196608$&26\\
\end{tabular}
\end{center}
Indeed the twisted constant budget is 25 and the only polar primary costs 24. The remaining coefficients follow by eta inversion. The orbifold $A\oplus Y$ has no weight one. Its weight-two product $u\cdot v=u_1v$ has identity $T/2$ for conformal vector $T$. For $u,v\in Y_2$ the product is invariant under the dual involution, hence equals $(u,v)T/12$ by $(T,T)=24$ and $T_1v=2v$. This is the spin factor product up to scale. Choose $(u,u)=24$. Then $(T\pm u)/2$ square to twice themselves and have squared norm 12. Each is a Virasoro vector by skew symmetry and the absence of weight one. Their mixed singular terms vanish since the two vectors are orthogonal with zero product, and the zero mode of either on itself equals its derivative, as does the zero mode of $T$. The dual involution exchanges these commuting central charge 24 vectors. This does not identify the full orbifold with a tensor product.

In the first row the sole field of weight $3/2$ in $A\oplus X$ generates the $N=1$ algebra. Normalize its leading coefficient to $2c/3$. The double pole vanishes and the Ward identity gives $2T$ at the simple pole since $A_2$ is one-dimensional. There is no further primary through weight two. Conversely assume the usual parity orbifold with two integral Ramond simple currents, both admitting holomorphic extensions and inverse orbifold duality. For this strict superconformal spectrum the Ramond ground count is one by the cusp formula of \cite{r11} at index four. Extending the even algebra by the constituent missing that ground state gives an extremal bosonic theory whose dual twisted sector contains the supercurrent. Compare the nearby construction in \cite{r4}. Neither row proves existence. The lattice obstruction in \cite{r15} applies to both. In particular an initial order-three lattice gauging of the kind treated there followed solely by steps prime to three cannot reach either extremal case.

\section{Scope and verification}
\emph{Existence.} At $c=24k$ the conjecture-based divisibility test of Lin and Pei \cite[Eq. (4.3)]{r8} requires $24/\gcd(24,2k)$ to divide $p(k)-p(k-1)$, where $p$ counts partitions. For $k=2,\ldots,8$ the divisors are $6,4,3,12,2,12,3$ and the constants are $1,1,2,2,4,4,7$. At $k=9,10$ the divisors are $4,6$ and the constants are $8,12$. Thus precisely $c=144,216,240$ pass among the nine. The conjectural obstruction includes $168$ and $192$. Theorem 1.3 uses no such conjecture. Passing this test does not establish existence.

The odd-index certificate uses \texttt{verify\_odd\_full.py}. Replay \texttt{fullall.log} with \texttt{replay\_odd\_certificate.py}. The archive also includes direct residue checks, operator estimates and auxiliary elliptic recursion tests. Run \texttt{Extremal\_Symmetry\_check.py} for the finite trace calculations and \texttt{verify\_extremal\_review.py} for the shorter Monster argument. At $c=24$ the script recovers the involution traces $276,4372$. For orders $5,7,13$ it tests only trivial phase. It does not establish a classification of anomalous actions at those primes.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.


\begin{thebibliography}{99}
\bibitem{r1} G. Höhn, \emph{Selbstduale Vertexoperatorsuperalgebren und das Babymonster}, thesis, Bonn, 1995.
\bibitem{r2} E. Witten, \emph{Three-Dimensional Gravity Revisited}, \href{https://arxiv.org/abs/0706.3359}{arXiv:0706.3359}.
\bibitem{r3} D. Gaiotto, \emph{Monster symmetry and Extremal CFTs}, \href{https://arxiv.org/abs/0801.0988}{arXiv:0801.0988}.
\bibitem{r4} G. Höhn, \emph{Self-Dual Vertex Operator Superalgebras of Large Minimal Weight}, \href{https://arxiv.org/abs/0801.1822}{arXiv:0801.1822}.
\bibitem{r5} C. Dong, H. Li and G. Mason, \emph{Modular-invariance of trace functions in orbifold theory and generalized Moonshine}, Comm. Math. Phys. \textbf{214} (2000), 1--56.
\bibitem{r6} S. Carnahan and M. Miyamoto, \emph{Regularity of fixed-point vertex operator subalgebras}, \href{https://arxiv.org/abs/1603.05645}{arXiv:1603.05645}.
\bibitem{r7} J. van Ekeren, S. Möller and N.~R. Scheithauer, \emph{Construction and classification of holomorphic vertex operator algebras}, J. Reine Angew. Math. \textbf{759} (2020), 61--99, \href{https://arxiv.org/abs/1507.08142}{arXiv:1507.08142}.
\bibitem{r8} Y.-H. Lin and D. Pei, \emph{Holomorphic CFTs and topological modular forms}, \href{https://arxiv.org/abs/2112.10724}{arXiv:2112.10724}.
\bibitem{r9} J.~H. Conway, R.~T. Curtis, S.~P. Norton, R.~A. Parker and R.~A. Wilson, \emph{Atlas of Finite Groups}, Oxford University Press, 1985. Character values from the \emph{GAP Character Table Library}.
\bibitem{r10} T. Creutzig, S. Kanade and A. R. Linshaw, \emph{Simple current extensions beyond semi-simplicity}, \href{https://arxiv.org/abs/1511.08754}{arXiv:1511.08754}.
\bibitem{r11} C.~M. Hong, \emph{No Baby Monster Symmetry in Witten's Extremal Superconformal Theory at $c=72$}, Zenodo (2027), \href{https://doi.org/10.5281/zenodo.25934982}{doi:10.5281/zenodo.25934982}.
\bibitem{r12} J. Maldacena, D. Simmons-Duffin and A. Zhiboedov, \emph{Looking for a bulk point}, \href{https://arxiv.org/abs/1509.03612}{arXiv:1509.03612}.
\bibitem{r13} A.~B. Zamolodchikov, \emph{Conformal symmetry in two-dimensional space: Recursion representation of conformal block}, Theor. Math. Phys. \textbf{73} (1987), 1088--1093.
\bibitem{r14} E. Perlmutter, \emph{Virasoro conformal blocks in closed form}, \href{https://arxiv.org/abs/1502.07742}{arXiv:1502.07742}.
\bibitem{r15} C.~M. Hong, \emph{Finite Symmetry Groups of Extremal Conformal Field Theories}, Zenodo (2027), \href{https://doi.org/10.5281/zenodo.25934985}{doi:10.5281/zenodo.25934985}.
\bibitem{r16} \emph{NIST Digital Library of Mathematical Functions}, Section~10.21, \emph{Zeros of Bessel and Hankel Functions}, \url{https://dlmf.nist.gov/10.21}.
\bibitem{r17} V. G. Kac and A. K. Raina, \emph{Bombay Lectures on Highest Weight Representations of Infinite Dimensional Lie Algebras}, World Scientific (1987).
\bibitem{r18} Y. Arike, K. Nagatomo and Y. Sakai, \emph{Vertex operator algebras, minimal models, and modular linear differential equations of order 4}, J. Math. Soc. Japan \textbf{70} (2018), 1347--1373, Section 2.
\bibitem{r19} Y.-Z. Huang, \emph{Two-Dimensional Conformal Geometry and Vertex Operator Algebras}, Progress in Mathematics \textbf{148}, Birkhäuser (1997).
\bibitem{r20} E. Frenkel and D. Ben-Zvi, \emph{Vertex Algebras and Algebraic Curves}, 2nd ed., Mathematical Surveys and Monographs \textbf{88}, American Mathematical Society (2004).
\end{thebibliography}
\end{document}